\documentclass[11pt,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage{fancyhdr}
\usepackage{booktabs,tabularx}
\usepackage[hyphens]{url}
\usepackage[unicode,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Exponential Separation, Local Spectral Gap and the Stuck–Zimmer Conjecture},pdfauthor={Xuyang Peng}}
\providecommand{\mathscr}{\mathcal}
\allowdisplaybreaks[1]
\setlist{itemsep=3pt,topsep=5pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\DeclareMathOperator{\supp}{supp}

\title{\Large\bfseries Exponential Separation, Local Spectral Gap\\and the Stuck--Zimmer Conjecture}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $\Delta$ be a countable dense subgroup of a connected center-free
simple real Lie group. Assume that for every finite symmetric $S\subset\Delta$ there is
$D>0$ such that each nonidentity element represented by a word of
length $n$ in $S$ has distance at least $e^{-Dn}$ from the identity
in the adjoint embedding. We prove
local spectral gap for the translation action. The main estimate
gives exponential escape from shrinking neighborhoods of all proper
closed connected subgroups, with a common rate for walks of arbitrarily
small support. We pass to a tuple of subspaces on which the orbit
map has injective differential. For compact simple groups a single
return estimate at the identity characterizes spectral gap for
symmetric adapted measures. Combining the local gap theorem with
results of Machado and Yifrach proves the Stuck--Zimmer dichotomy
for connected semisimple real Lie groups of real rank at least two
with finite center and no compact factors.
\end{abstract}

\section{Introduction}
\label{sec:intro}

A lower bound on the distance of a word from the identity gives
information about one point of a Lie group. Spectral gap arguments
often require information near every proper connected closed subgroup.
Even if two words are well separated, they can lie arbitrarily close
to the same subgroup. We prove that in a simple Lie group the passage
from point separation to subgroup escape can be made by testing a
random walk on several subspaces of the Lie algebra at once.

\subsection{Separation and spectral gap}

Let $G$ be a connected simple real Lie group with trivial center,
$\mathfrak g$ its Lie algebra, and $\Delta<G$ a countable dense
subgroup. For a finite symmetric set $S\subset\Delta$ let
$S^{\le n}$ denote the words of length at most $n$, evaluated in
$G$. We say that $\Delta$ has \emph{exponential separation} if
for every such $S$ there is $D(S)>0$ with
\[
 \|\operatorname{Ad}(g)-I\|\ge e^{-D(S)n}
       \qquad(g\in S^{\le n}\setminus\{1\},\ n\ge1).
\]
For a finitely generated group one generating set suffices.

\begin{quote}
\textbf{Local gap theorem (Theorem~\ref{thm:local}).}
Exponential separation implies local spectral gap for
$\Delta\curvearrowright G$. For each relatively compact identity
neighborhood $B$ there are a finite set $E\subset\Delta$ and
$C<\infty$ such that
\[
  \|f\|_{L^2(B)}\le C\max_{g\in E}\|f(g^{-1}\cdot)-f\|_{L^2(B)}
        \qquad\left(f\in L^2(G),\ \int_B f=0\right).
\]
\end{quote}

Boutonnet, Ioana and Salehi Golsefidy~\cite{BISG} prove local
spectral gap under an algebraicity hypothesis on the adjoint
matrices. Their flattening theorem applies more generally, given
a family of small walks satisfying quantitative escape estimates.
The problem of obtaining the required estimates from separation
arises explicitly in Machado--Yifrach~\cite[discussion after
Theorem~3]{MY}. For comparison, Becker and Breuillard~\cite[Theorem~1.3 and \S1.5.6]{BeBr}
give anti-concentration for membership in algebraic varieties
and discuss polynomial tests on superexponentially small intervals.
Our estimate uses neighborhoods of radius $e^{-Dn}$ at time $2n$,
simultaneously for all proper connected closed subgroups.

In the compact setting, Bourgain and Gamburd~\cite[Theorem~4]{BG06}
proved the implication from exponential separation to spectral gap
for free generators in $\mathrm{SU}(2)$. Breuillard~\cite[p.~7,
after Corollary~1.11]{Br} also records their sufficient condition
for a pair of generators in terms of the proportion of reduced words
returning exponentially close to the identity. In higher dimension,
the proof for algebraic generators of $\mathrm{SU}(d)$ in
\cite[\S9, (9.2)--(9.3)]{BGd} uses lower bounds on polynomial
evaluations in addition to separation of words.

For a connected compact simple group $G$ we can work with a given measure. Let
$\lambda$ be a symmetric probability whose support generates a
dense subgroup. Corollary~\ref{cor:compact} gives the equivalence
\[
 \|\lambda*\cdot\|_{L^2_0(G)}<1
 \quad\Longleftrightarrow\quad
 \exists\,D,c>0\quad
 \lambda^{*2n}(B_{e^{-Dn}}(1))\le e^{-cn}
       \quad\text{for all large }n.
\]
In particular this reduces the all-subgroup test of Benoist and
de Saxc\'e~\cite{BdS} to the test at the identity. Here the center
may be finite and the measure may have infinite support.

\subsection{Stabilizers}

A projected discrete group provides a natural source of exponential
separation. Machado and Yifrach~\cite{MY} control the distance of
a projected element from the identity by the height of its other
coordinate. On a fixed finite alphabet that height grows at most
exponentially. Their stabilizer criterion then turns local spectral
gap into a statement about invariant probability spaces.

\begin{quote}
\textbf{Stabilizer theorem (Theorem~\ref{thm:stuck}).}
Let $G$ be a connected semisimple real Lie group of real rank at
least two, with finite center and no compact factors. For every
probability preserving action on a standard probability space in
which each simple factor acts ergodically, almost every stabilizer
is central or the action is essentially transitive.
\end{quote}

This gives the dichotomy in \cite[Conjecture~5.3]{Gel}. Stuck
and Zimmer~\cite{SZ} treated groups with property~(T).
Creutz~\cite[Corollary~9.8]{Creutz} and Hartman and
Tamuz~\cite[Corollary~1.4]{HT} showed that one factor with
property~(T) suffices. Machado and Yifrach~\cite[Theorems~1--2]{MY}
proved the stabilizer assertion for irreducible lattices in real
Lie groups and obtained the ambient product case in the presence
of a factor locally isomorphic to $\mathrm{SL}_2(\R)$. The
application here concerns in particular products having neither
kind of factor, such as $\mathrm{PSL}_2(\C)^2$. In this example the
projected simple group has proper noncompact semisimple subgroups.

\subsection{From one point to a tuple}

Consider the action on the Grassmannians of proper nonzero
subspaces of $\mathfrak g$. A word close to a positive-dimensional
connected subgroup nearly fixes its Lie algebra. If this happens
too often, smoothing a small ball around the subspace by the walk
produces a nearly invariant unit vector in a space of half-densities.
The square of this vector gives a probability law on subspaces.

Choose the steps of the walk so that for any nonzero $X\in\mathfrak g$
the chance that $X$ stabilizes a sample subspace infinitesimally is
small. With $d=\dim\mathfrak g$, a tuple of $d$ independent samples
then has injective orbit differential with high probability. We cut
off the tuples where this differential is poorly conditioned. The
remaining vector still has a large return under the diagonal action.
On the other hand, two words moving the same tuple between prescribed
small balls must either be far apart or coincide by exponential
separation. A count in the adjoint representation now contradicts
the large return.

Section~\ref{sec:cutoff} gives the tensor estimate. In
Section~\ref{sec:escape} we quantify both competing bounds, keeping
the escape exponent fixed while shrinking the support. In
Section~\ref{sec:other} we treat compact groups and smooth actions
on compact manifolds. Section~\ref{sec:stabilizers} proves the
stabilizer theorem and derives a scalar spectral gap for lattice
quotients of a product of two simple groups.
\section{A tensor estimate with a cutoff}\label{sec:cutoff}

We isolate the effect of discarding a small part of a tensor power.
The tensor coordinates are sampled independently, but after the
cutoff we move them by a common group element.

Let $U$ be a strongly continuous unitary representation of a locally
compact second countable group on an $L^2$ space. Assume $U(g)$
preserves nonnegative functions. Write $U(\mu)=\int U(g)\,d\mu(g)$.
For a symmetric probability $\mu$ suppose $P=U(\mu)$ is positive
as an operator. This holds for lazy measures, those giving the
identity mass at least $1/2$, and for convolution squares of
symmetric measures. Given a nonnegative unit vector $f_0$ put
\[
        p=\|P^n f_0\|>0,\qquad f=p^{-1}P^n f_0 .
\]
Take the diagonal representation $V=U^{\otimes k}$, an orthogonal
projection $B$ on its space and
\[
 \Phi=B f^{\otimes k},\qquad
 \epsilon=\|\Phi-f^{\otimes k}\|,\qquad
 v_{\mathbf w}=B\bigotimes_{i=1}^k U(w_i)f_0 .
\]
The projection may be multiplication by the indicator of a set
that is moved by the action.

\begin{lemma}\label{lem:cut}
Let $\mathbf w,\mathbf v$ be independent tuples with all $2k$
entries independently distributed according to $\mu^{*n}$. Then
for all $m,n,k\ge1$,
\begin{equation}\label{eq:tr5}
 p^{2k}\big(p^{k/n}-2\epsilon\big)_+^{2m}
 \ \le\ L:=
 \mathbb E_{\mathbf w,\mathbf v}
 \int |\langle V(g)v_{\mathbf w},v_{\mathbf v}\rangle|\,
                     d\mu^{*2m}(g) .
\end{equation}
\end{lemma}

\begin{proof}
The spectral law of $P$ at $f_0$ is supported on $[0,1]$.
The ratio of its moments of orders $2n+1$ and $2n$ is
$\langle Pf,f\rangle$, which is at least $p^{1/n}$ by monotonicity
of probability $L^p$ norms. Since $\langle U(g)f,f\rangle\ge0$,
Jensen's inequality gives
\[
 \langle V(\mu)\Phi,\Phi\rangle
 \ge \int\langle U(g)f,f\rangle^k\,d\mu(g)-2\epsilon
 \ge p^{k/n}-2\epsilon .
\]
As $\|\Phi\|\le1$, the even spectral moment of order $2m$ is
at least $(p^{k/n}-2\epsilon)_+^{2m}$. Indeed one may complete
the spectral measure to a probability by adding mass at zero.
Independence gives $\mathbb E_{\mathbf w} v_{\mathbf w}=p^k\Phi$.
Expand the two vectors in
$p^{2k}\langle V(\mu)^{2m}\Phi,\Phi\rangle$ using this identity
and take absolute values.
\end{proof}

For indicators of small balls, the integral on the right is bounded
by the probability of moving one support to meet the other. We will
bound that probability for each pair of tuples separately. The
estimate also permits discarding an exceptional family of pairs at
a cost equal to its probability.
\section{Exponential separation and local spectral gap}\label{sec:escape}

We work in the adjoint embedding of a connected center-free
simple real Lie group. Fix a Euclidean norm on its Lie algebra and
use the Hilbert--Schmidt norm on matrices. All neighborhoods of
subgroups in this section use the corresponding matrix distance.

\begin{theorem}[Exponential separation]\label{thm:local}
Let $G$ be a connected simple real Lie group with trivial center and $\Delta<G$ a countable dense subgroup. Assume that for every finite symmetric $S\subset\Delta$ there exists $D(S)>0$ such that
\begin{equation}
\|\operatorname{Ad}(g)-I\|\ge e^{-D(S)n}
\quad(g\in S^{\le n}\setminus\{1\},\ n\ge1).
\label{eq:dg1}
\end{equation}
Then $\Delta\curvearrowright G$ has local spectral gap. For any relatively compact neighborhood $B$ of the identity there are a finite $E\subset\Delta$ and a constant $C$ such that
\[
\|f\|_{L^2(B)}\le C\max_{g\in E}\|f(g^{-1}\cdot)-f\|_{L^2(B)}
\qquad(f\in L^2(G),\ \int_B f=0).
\]
It suffices that a finitely generated dense subgroup satisfy \eqref{eq:dg1} on one generating set. In particular, for compact $G$ this gives spectral gap on $L^2_0(G)$.
\end{theorem}

Here $S^{\le n}$ is the set of words of length at most $n$ in $S$, evaluated in the group. We take the Hilbert--Schmidt matrix distance in the adjoint embedding. Changing a faithful matrix norm changes only the constants. For the assertion about a dense subgroup generated by one finite set, apply the theorem to that subgroup, observing that each finite test changes word length by at most a fixed factor.

The main step turns separation from the identity into escape from \emph{all} proper connected closed subgroups. Large return probability of a subspace yields an almost invariant vector on a Grassmannian. Several independent copies of this vector retain almost invariance after a cutoff to tuples with discrete common stabilizer. The return probability of such a tuple is controlled by point separation. The near-identity generators are chosen so the escape rate is uniform even though the separation exponent and the cutoff may depend on the generators.

\subsection{A small walk with two uniform estimates}\label{sub:dg1}

Write $\mathfrak g=\operatorname{Lie}(G)$, $d=\dim\mathfrak g$, and fix a Euclidean structure. Let $M$ be the disjoint union of the Grassmannians of nonzero proper real subspaces of $\mathfrak g$, with their standard Riemannian metrics and volume. Write $gL=\operatorname{Ad}(g)L$ and
\[
\mathfrak n(L)=\{X\in\mathfrak g:[X,L]\subseteq L\}.
\]
This Lie stabilizer is proper by simplicity. Write $N(g)=\max(\|\operatorname{Ad}(g)\|_{\rm op},\|\operatorname{Ad}(g^{-1})\|_{\rm op})$. Given any sufficiently small $\eta>0$, take a finite symmetric probability $\mu$ on $\Delta$, supported where $N(g)\le e^\eta$, as follows.

\begin{itemize}
\item Give weight $1/2$ to the identity and $1/4$ to the simple random walk on a free pair in an arbitrarily small identity neighborhood. Such pairs exist by Breuillard--Gelander, Theorem~1.1~\cite{BG} and their supplement~\cite{BGnew}, since a dense free subgroup contains noncommuting elements in every identity neighborhood.
\item For the last $1/4$ take the symmetrization of the uniform measure on $s_1,\ldots,s_m$ in the same neighborhood. With $r=\dim_{\mathbb R}\operatorname{span}\operatorname{Ad}(G)$, choose $m$ so that $(r-1)/m<1/(10^8d)$. Choose the elements so \emph{any} $r$ of the matrices $\operatorname{Ad}(s_i^{-1})$ span that space. For each choice of indices this is the nonvanishing of a real analytic determinant which is nonzero somewhere. Use connectedness, finite intersection of dense open sets and density of $\Delta$.
\end{itemize}

First, on the discrete group the regular norm and hence the largest atom satisfy
\begin{equation}
\|\lambda_\Delta(\mu)\|\le q:=3/4+\sqrt3/8<1,\qquad
\sup_g\mu^{*n}(g)\le q^n .
\label{eq:dg2}
\end{equation}
Here the normalized tree adjacency has norm at most $\sqrt3/2$, by orienting the four-regular tree toward one end and using Cauchy--Schwarz on the three children per vertex.

Second, let $U$ be the unitary action on $L^2(M)$ by pushforward of half-densities. Thus $U(g)$ preserves nonnegativity and $|U(g)f|^2\,dL=g_*(|f|^2\,dL)$. Write $P=U(\mu)$, a positive contraction. For a unit vector $f$ put $\sigma_f=|f|^2\,dL$. If $\langle Pf,f\rangle\ge 1-a$, then
\begin{equation}
\frac1m\sum_i \|(s_i)_*\sigma_f-\sigma_f\|_{\rm TV}\le 8\sqrt a ,
\label{eq:dg3}
\end{equation}
using total variation mass. Indeed the mean squared displacement under $\mu$ is at most $2a$, and variation is at most twice the vector displacement. The same inequality passes to any weak limit $\sigma$ of these probabilities by lower semicontinuity. For every $0\ne X\in\mathfrak g$,
\begin{equation}
\sigma\{L:X\in\mathfrak n(L)\}\le (r-1)/m + 8\sqrt a .
\label{eq:dg4}
\end{equation}
For fixed $L$, at most $r-1$ of the $s_i$ can put $X$ in $\mathfrak n(s_i L)$. Otherwise $\mathfrak n(L)$ would contain the span of the full adjoint orbit of $X$, which is $\mathfrak g$. Integrating gives \eqref{eq:dg4}.

Choose $a>0$ depending only on $d$ so small that $8\sqrt a<1/(10^8d)$ and $da<10^{-4}$. For a tuple $\mathbf L=(L_1,\ldots,L_d)\in M^d$ let $b(\mathbf L)$ be the least singular value of the differential at the identity of $g\mapsto g\mathbf L$. Its kernel is $\bigcap_i\mathfrak n(L_i)$. With $\sigma$ as above,
\begin{equation}
\sigma^{\otimes d}\{b=0\}\le d\big((r-1)/m+8\sqrt a\big)<2\cdot10^{-8} .
\label{eq:dg5}
\end{equation}
Indeed while the intersection is nonzero, choose a nonzero vector in it. Conditional on the previous entries, failure of a strict dimension drop requires this vector to lie in the next stabilizer. Apply \eqref{eq:dg4} and the union bound. The choice can be made by projecting the first available basis vector onto the intersection.

\subsection{Returns to a subspace}\label{sub:dg2}

We give the order of choices explicitly. Write $m_0$ for the
maximum of the dimensions of the components of $M$ and put
$C_*=6dm_0+4d^2$. Choose $a$ as above and then $c>0$ and
$\eta_0>0$ so small that
\begin{equation}\label{eq:rates}
 e^{-(c+6m_0\eta_0)/2}>1-a,\qquad
 dc+C_*\eta_0<2\log(0.99/q).
\end{equation}
These strict inequalities are possible because $q=3/4+\sqrt3/8<0.99$.
Shrink $\eta_0$ and fix $\beta>0$ so that
$d^2(2\eta_0+\beta)<c/8$. The following table records what can
vary. Its last two rows concern the passage to small support in
\S\ref{sub:dg3}.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}p{.31\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Parameters & Data used to choose them \\
\midrule
$m,r,a,q,c,\eta_0,\beta$ & The group and fixed geometric data.\\
\addlinespace[3pt]
$\mu$, $S=\supp\mu$ & The dense subgroup and the chosen $0<\eta<\eta_0$.\\
\addlinespace[3pt]
$D(S),D,D_1$ & The selected generators, their separation and $\eta$.\\
\addlinespace[3pt]
$\kappa,O_\kappa,C_\kappa$ & The fixed walk and geometry, uniformly in the starting subspace and time.\\
\addlinespace[3pt]
$n_0$ & All preceding choices, fixed before testing $L$ and $n\ge n_0$.\\
\addlinespace[3pt]
$d_1,d_2$ & Fixed before the support scale $\epsilon_\ell$ tends to zero.\\
\addlinespace[3pt]
$\delta_0(\ell)$ & The chosen $\ell$ and the preceding data.\\
\bottomrule
\end{tabularx}
\end{center}

\begin{proposition}[Uniform return exponent]\label{prop:rates}
For every $0<\eta<\eta_0$ take the walk of \S\ref{sub:dg1} and
put $D=4D(S)+10\eta+1$. There is $n_0$ such that for $n\ge n_0$,
\begin{equation}
 \sup_{L\in M}\mu^{*2n}
 \{g:\operatorname{dist}(gL,L)\le e^{-Dn}\}\le e^{-cn}.
 \label{eq:dg6}
\end{equation}
\end{proposition}

\begin{proof}
\emph{A cutoff for the fixed walk.}
The space of probabilities $\sigma$ on $M$ satisfying the variation
bound \eqref{eq:dg3} with $\sigma$ in place of $\sigma_f$ is weakly
compact by lower semicontinuity. Every such $\sigma$ satisfies
\eqref{eq:dg4} and \eqref{eq:dg5}. Choose $\kappa>0$ so that
\[
              \sigma^{\otimes d}\{b\le\kappa\}<10^{-6}
\]
for every measure in this compact space. Indeed for each integer
$j\ge1$ the condition $\sigma^{\otimes d}\{b\le1/j\}\ge10^{-6}$
defines a closed subset by weak continuity of product measures and
the closed-set inequality. These sets decrease to the empty set by
\eqref{eq:dg5}, so one is empty. This choice allows the cutoff to
deteriorate as the walk changes without affecting \eqref{eq:rates}.

\emph{The cost of normalization.}
On each Grassmannian the differential of a linear change of
coordinates $A$ has norm at most $\|A\|_{\rm op}\|A^{-1}\|_{\rm op}$.
In the tangent model $\operatorname{Hom}(L,\mathfrak g/L)$ it is
postcomposition with the quotient map induced by $A$ and
precomposition with $(A|_L)^{-1}$. A word of length $k$ and its
inverse therefore have Lipschitz constant at most $e^{2\eta k}$.

Assume the probability at some $L$ in \eqref{eq:dg6} exceeds
$e^{-cn}$, and put $\delta_n=e^{-Dn}$. Take $f_0$ to be the
$L^2$-normalized indicator of $B(L,4\delta_n)$. For a contributing
word $g$ the original ball and its image contain
$B(gL,\delta_n e^{-4\eta n})$ in their intersection. On a component
of dimension $s$ the volume ratio to the original ball is at least
$C^{-1}e^{-4s\eta n}$, by uniform small-ball comparison on the
finitely many compact components. The half-density Jacobian is
at least $e^{-2s\eta n}$. Integrating gives
\begin{equation}
 \|P^n f_0\|^2=\langle P^{2n} f_0,f_0\rangle
       \ge C^{-1} e^{-(c+6m_0\eta)n}.
 \label{eq:dg7}
\end{equation}
Take $f=P^n f_0/\|P^n f_0\|$. For the spectral law $\vartheta$ of $P$ at $f_0$, the Rayleigh quotient at $f$ is $\int t^{2n+1}\,d\vartheta/\int t^{2n}\,d\vartheta$. Monotonicity of probability $L^p$ norms gives
\[
\langle Pf,f\rangle\ge\langle P^{2n} f_0,f_0\rangle^{1/(2n)}\ge 1-a
\]
for all sufficiently large $n$, by the first inequality in
\eqref{eq:rates}. The measure $\sigma_f$ therefore belongs to the
compact space above. With the cutoff already fixed we have
\[
F=f^{\otimes d},\qquad \Phi=1_{\{b>\kappa\}}F,\qquad \|F-\Phi\|\le 10^{-3} .
\]
For the diagonal action $U_d(g)=U(g)^{\otimes d}$ we have
\[
\langle U_d(\mu)F,F\rangle
=\int\langle U(g)f,f\rangle^d\,d\mu(g)\ge(1-a)^d .
\]
Here $f\ge0$. Thus $\langle U_d(\mu)\Phi,\Phi\rangle\ge 0.99>q$.
Since $\|\Phi\|\le1$, the spectral theorem gives
\begin{equation}
\langle U_d(\mu^{*2n})\Phi,\Phi\rangle\ge 0.99^{2n}.
\label{eq:dg8}
\end{equation}

This is the lower estimate in \eqref{eq:tr5} with $k=d$ and $m=n$ after normalization. We give the upper estimate explicitly, keeping track of both the word length and the scale of the cutoff. The expansion of $F$ is a positive linear combination of the following unit vectors
\[
\bigotimes_{i=1}^d U(w_i) f_0,\qquad |w_i|\le n,
\]
with coefficient sum $\|P^n f_0\|^{-d}$. Multiply each by the same cutoff, which only reduces its norm. Fix one source and one target term after cutoff. Call a tuple good if $b>\kappa$. If a word $g$ of length at most $2n$ contributes a nonzero pairing, it sends some good tuple in the source support into the target support. For a nonzero source term fix a good tuple $\mathbf L_*$ in the source support, independent of $g$. For any two contributing words $g,h$,
\begin{equation}
\operatorname{dist}(h^{-1}g\mathbf L_*,\mathbf L_*)\le 24\sqrt d\, e^{-Dn+10\eta n}.
\label{eq:dg9}
\end{equation}
Indeed let $X_g,X_h$ be source tuples with $gX_g,hX_h$ in the
target support. Both support diameters are at most
$R_n=8\sqrt d\,e^{-Dn+2\eta n}$. In the product metric,
\[
\begin{aligned}
 d_M(h^{-1}g\mathbf L_*,\mathbf L_*)
 &\le e^{8\eta n}d_M(\mathbf L_*,X_g)
       +e^{4\eta n}d_M(gX_g,hX_h)+d_M(X_h,\mathbf L_*)\\
 &\le (e^{8\eta n}+e^{4\eta n}+1)R_n .
\end{aligned}
\]
Here $d_M$ denotes distance on $M^d$ within the given component.

On $\{b\ge\kappa\}$, Taylor's formula in exponential coordinates
gives $d_M(\exp(X)\mathbf L_*,\mathbf L_*)\ge\kappa\|X\|-C\|X\|^2$
for small $X$, uniformly by compactness. Thus on a fixed identity
neighborhood $O_\kappa$ we have
\[
 \|\operatorname{Ad}(u)-I\|\le
 C_\kappa d_M(u\mathbf L_*,\mathbf L_*) .
\]
If $h^{-1}g\in O_\kappa$, the right side is at most
$24\sqrt d\, C_\kappa e^{-(4D(S)+1)n}$ by \eqref{eq:dg9}.
For large $n$ this is strictly smaller than $e^{-4D(S)n}$.
Since $h^{-1}g$ has length at most $4n$, \eqref{eq:dg1} forces $g=h$.

The adjoint matrices lie in a box of side $2e^{2\eta n}$ in
$\R^{d^2}$. Subdivide it into cubes of side $c_\kappa e^{-2\eta n}$.
Two matrices in one cube have
$\|\operatorname{Ad}(h^{-1}g)-I\|\le d c_\kappa$, since
$\|\operatorname{Ad}(h^{-1})\|_{\rm op}\le e^{2\eta n}$.
The adjoint map is a topological embedding, so $c_\kappa>0$
can be fixed to ensure $h^{-1}g\in O_\kappa$.
Each cube contains at most one contributing group element, giving
a bound $C'_\kappa e^{4d^2\eta n}$ on their number.

Each pairing has absolute value at most one. By \eqref{eq:dg2}, \eqref{eq:dg7} and the squared coefficient sum, \eqref{eq:dg8} implies
\[
0.99^{2n}
 \le C'_\kappa e^{4d^2\eta n}q^{2n}\|P^n f_0\|^{-2d}
 \le C''_\kappa e^{(dc+C_*\eta)n}q^{2n}.
\]
The second inequality of \eqref{eq:rates} contradicts this for all
large $n$, independently of $L$. All constants involving the cutoff
are outside the exponential.
\end{proof}

\subsection{Small support and local gap}\label{sub:dg3}

For a proper connected closed $H<G$ of positive dimension let $L=\operatorname{Lie}(H)\in M$. If a word $g$ of length at most $2n$ is within $\rho$ of $H$ in the adjoint matrix metric, then
\[
\operatorname{dist}(gL,L)\le C e^{2\eta n}\rho .
\]
Indeed $\operatorname{Ad}(h)L=L$ for $h\in H$, so the component of $\operatorname{Ad}(g)|_L$ perpendicular to $L$ has norm at most $\rho$, and the inverse has norm at most $e^{2\eta n}$. For $H=\{1\}$ use any line. Choosing $D_1=D+2\eta+1$, \eqref{eq:dg6} gives
\begin{equation}
\mu^{*2n}(H^{(e^{-D_1 n})})\le e^{-cn}
\label{eq:dg10}
\end{equation}
for every such $H$ and all large $n$.

We need the small-support version of \eqref{eq:dg10} used by Boutonnet--Ioana--Salehi Golsefidy (BISG), Theorem~6.7~\cite{BISG}. Fix any $0<\eta<\eta_0$, hence also the walk and $D_1$. Use $\beta$ chosen after \eqref{eq:rates}. For large $\ell$ divide the matrix box of side $2e^{\eta\ell}$ into cubes of side $e^{-(\eta+\beta)\ell}$. There are at most $e^{c\ell/4}$ cubes. Condition $\mu^{*\ell}$ on a heaviest cube, calling the result $\rho_\ell$. Then
\[
\nu_\ell=\check\rho_\ell*\rho_\ell,\qquad
\operatorname{supp}\nu_\ell\subset B_{\epsilon_\ell}(1),\qquad
\epsilon_\ell=e^{-\beta\ell/2},\qquad
\nu_\ell\le e^{c\ell/2}\mu^{*2\ell}.
\]
The constants $\beta,\eta$ are fixed before $\ell$ grows. The support assertion follows by multiplying a difference of two matrices in the cube by the inverse of the first. The measure domination uses symmetry of $\mu$. Consequently
\[
\nu_\ell^{*2j}(H^{(e^{-2D_1\ell j})})\le e^{-c\ell j}
\]
by \eqref{eq:dg10} at $n=2\ell j$. Indeed the domination
cost is $e^{c\ell j}$ and the return bound is $e^{-2c\ell j}$.
With $d_2=\beta/(8D_1)$ and $j=\lfloor d_2\log(1/\delta)/\log(1/\epsilon_\ell)\rfloor$ we have
\[
\frac{\log(1/\delta)}{8D_1}\le \ell j\le \frac{\log(1/\delta)}{4D_1}
\]
for all sufficiently small $\delta$ at each fixed large $\ell$. Thus
$\nu_\ell^{*2j}(H^{(\delta)})\le\delta^{c/(8D_1)}$.
Both exponents in the BISG hypothesis are fixed as $\ell\to\infty$.

We have now verified the hypotheses with $d_1=c/(8D_1)$ and $d_2=\beta/(8D_1)$. By BISG Theorem~6.7, for any relatively compact domain, convolution by $\nu_\ell$ on functions supported there has norm at most $\epsilon_\ell^{c'}$ off a finite-dimensional subspace for a fixed $c'>0$. Once the norm is below $1/2$, the maximum displacement by a support element is at least half the vector norm there. BISG~\cite[Proposition 2.6]{BISG} gives local spectral gap. For compact $G$ take the whole group as domain. $\square$
\section{Compact groups and smooth actions}\label{sec:other}
\subsection{Compact groups need only one return estimate}\label{sub:dg4}

\begin{corollary}[An identity return criterion]\label{cor:compact}
Let $G$ be a connected compact simple Lie group with a bi-invariant Riemannian metric, and $\lambda$ a symmetric Borel probability whose support generates a dense subgroup. Then $\|\lambda*\cdot\|_{L^2_0(G)}<1$ if and only if there exist $D,c>0$ with
\begin{equation}
\lambda^{*2n}(B_{e^{-Dn}}(1))\le e^{-cn}\qquad(n\text{ sufficiently large}).
\label{eq:dg11}
\end{equation}
\end{corollary}

The support can be infinite. Benoist--de Saxcé, Definition 2.2 and Theorem~2.3~\cite{BdS} test the neighborhoods of all proper closed connected subgroups, which gives necessity by taking the trivial subgroup.

\begin{proof}[Proof of sufficiency] By taking two independent products of length $k$, \eqref{eq:dg11} implies
\begin{equation}
\sup_g\lambda^{*k}(B_{e^{-Dk}/2}(g))\le e^{-ck/2}.
\label{eq:dg12}
\end{equation}
Take the adjoint-invariant metric on $\mathfrak g$ so that the action on $M$ is isometric. We apply the argument of \S\ref{sub:dg2} to $\mu=\lambda^{*2}$ with $P=U(\mu)\ge0$. Fix $D'>4D$ and suppose the supremum in \eqref{eq:dg6} at radius $e^{-D'n}$ fails to decay exponentially. Along a subsequence there are $L_n$ with return probabilities $e^{-o(n)}$. Estimate \eqref{eq:dg7} and the subsequent normalization now give $\|P^n f_0\|\ge e^{-o(n)}$ and $\langle Pf,f\rangle\to1$ since all metric distortion factors equal one.

Every weak limit $\sigma$ of the squared densities is $G$-invariant. Indeed the $\mu$-average of the variation distances in \eqref{eq:dg3} tends to zero, so the limit is invariant under almost every step, hence under the support by continuity. The closed subgroup generated by products of two steps of $\lambda$ has index at most two in $G$ by symmetry and density, and $G$ is connected. For any nonzero $X$, the set of $g$ with $\operatorname{Ad}(g^{-1})X\in\mathfrak n(L)$ is Haar-null for each $L$ by analyticity and simplicity. Haar averaging therefore gives zero in \eqref{eq:dg4}. In particular $\sigma^{\otimes d}\{b=0\}=0$.

Choose a fixed $\kappa$ so the lower bound on $\langle U_d(\mu)\Phi,\Phi\rangle$ before \eqref{eq:dg8} is any prescribed $r<1$, for all large indices of a subsequence. The positive sums of translated indicators in \S\ref{sub:dg2} are now integrals with coefficient mass $e^{o(n)}$. For each pair of terms, \eqref{eq:dg9} and the same local inverse estimate show that the contributing $g$ lie in a bounded number (depending on $\kappa$) of balls of radius $C_\kappa e^{-D'n}$. Indeed cover the compact group by finitely many sets with pairwise differences in $O_\kappa$ within each set. The local inverse bound here is used for Riemannian distance to the identity inside $O_\kappa$, by the inverse function theorem on an injective minor. It therefore allows a finite center. By \eqref{eq:dg12} at $k=4n$, the upper bound on the pairing is $e^{-2cn+o(n)}$, contradicting $r^{2n}$ for $r>e^{-c}$.

As in \S\ref{sub:dg3}, the return estimate implies exponential escape for $\lambda^{*4n}$ from all proper connected closed subgroups, since an element near a subgroup nearly fixes its Lie algebra. Apply Benoist--de Saxcé to $\lambda^{*4}$ and use self-adjointness. \end{proof}

\subsection{Small balls on a compact manifold}\label{sub:actions}

\begin{corollary}\label{cor:balls}
Under the exponential separation hypothesis of Theorem~\ref{thm:local}, let $G$ act smoothly on a compact Riemannian manifold $Y$ without a global fixed point. There is a finitely supported symmetric lazy walk $\mu$ in $\Delta$, supported in any prescribed identity neighborhood, and constants $D,c>0$ such that
\begin{equation}
\sup_{y,z\in Y}\mu^{*n}\{g:d(gy,z)\le e^{-Dn}\}\le e^{-cn}
\quad(n\text{ large}).
\label{eq:tr7}
\end{equation}
The rate $c$ may be chosen independently of the neighborhood. The scale $D$ may depend on the chosen generators. The same walk works for any prescribed finite list of such actions. In particular this applies to products of flag varieties even in the presence of lower-dimensional orbits.
\end{corollary}

\begin{proof} Use the walk of \S\ref{sub:dg1}, choosing the neighborhood so small that all steps and inverses have Lipschitz constants at most $e^\eta$ on $Y$ as well. Use a smooth volume and the unitary action on half-densities. For $y\in Y$ let $\mathfrak s_y$ be the kernel of the infinitesimal action at $y$. It is proper by connectedness and the hypothesis, the incidence condition $X\in\mathfrak s_y$ is closed, and $\mathfrak s_{gy}=\operatorname{Ad}(g)\mathfrak s_y$. These three facts give \eqref{eq:dg3}--\eqref{eq:dg5} of Theorem~\ref{thm:local} with $\mathfrak s_y$ in place of $\mathfrak n(L)$, without any constancy assumption on the stabilizer dimensions.

If a ball at $y$ of radius $e^{-D_0n}$ has return probability $>e^{-c_0n}$ at time $2n$ (starting at its center), take its fourfold enlargement for $f_0$ in \eqref{eq:tr5}. Then $p^2\ge C^{-1}e^{-(c_0+C\eta)n}$ by the same intersection-of-balls estimate. If this happens for arbitrarily large $n$, take a weak limit of the squared densities of $f$. With $c_0,\eta$ sufficiently small the incidence estimate just proved gives a fixed $\kappa>0$ on a subsequence with $\epsilon\le10^{-3}$ on cutting $Y^{\dim G}$ to tuples whose orbit differential has least singular value $>\kappa$. Compactness and Taylor's formula give the uniform local inverse bound there. Every pair of translated product indicators after cutoff can meet under at most $C_\kappa e^{C\eta n}$ elements of word length at most $2n$ for $D_0>4D(S)+C\eta+1$, by precisely the matrix-box count in \S\ref{sub:dg2}. Thus in \eqref{eq:tr5}, $L\le C_\kappa e^{C\eta n}q^{2n}$ for $m=n$ and $k=\dim G$. Choosing $c_0,\eta$ small enough makes the left side exponentially larger. All rate choices precede the choice of $S$, $D_0$ and $\kappa$.

Here $C$ can depend on the manifold and its dimension, which is harmless for a finite list of actions. For independent length $n$ products $g,h$ both sending $y$ within $e^{-Dn}$ of $z$, the product $h^{-1}g$ moves $y$ by at most $2e^{\eta n-Dn}$. Taking $D>D_0+\eta$ gives \eqref{eq:tr7} with $c=c_0/2$. \end{proof}

For each source and target ball of radius $e^{-(D+2\eta)n}$, the norm of the compression of the time-$n$ walk between their $L^2$ spaces is at most $e^{-cn}$ for large $n$, simultaneously for every measurable unitary cocycle. Indeed a contributing word must send the center of the source within $e^{-Dn}$ of the target center. Integrating the norm-one bound gives the assertion with no fiber dimension loss.
\section{The Stuck--Zimmer conjecture for real groups}\label{sec:stabilizers}

\begin{theorem}\label{thm:stuck}
Let $G$ be a connected semisimple real Lie group with finite center, no compact factors and real rank at least two. Suppose it acts on a standard probability space preserving probability, with every simple factor acting ergodically. Then almost every stabilizer is central, or the action is essentially transitive. In particular for trivial center every such action is essentially free or essentially transitive, as in Gelander, Conjecture 5.3~\cite{Gel}.
\end{theorem}

The simple case follows from Stuck--Zimmer~\cite{SZ}, also
Gekhtman--Machado--Solan--Yifrach~\cite[Theorem~C]{GMSY} in the
center-free formulation. For products we use the height estimate
and the stabilizer criterion of Machado and Yifrach~\cite{MY},
abbreviated MY. Theorem~\ref{thm:local} supplies the local gap
between these two steps.

\subsection{Dense projections of discrete groups}\label{sub:proj1}

Let $G=A\times B$ be center-free with $A$ simple and $B$ a nonempty semisimple product, both without compact factors. If $\Sigma<G$ is discrete and both projections are dense, then
\[
p_A(\Sigma)\curvearrowright A\quad\text{has local spectral gap}.
\]

Indeed MY~\cite[Lemma 5]{MY} gives $c,D>0$ such that
\[
\|\operatorname{Ad}(\gamma_A)-I\|\ge c\,N_B(\gamma_B)^{-D}
\qquad(\gamma\in\Sigma,\ \gamma_A\ne e),
\]
where $N_B$ bounds the operator norms of the adjoint matrix and its inverse. For any finite symmetric set of the first projection choose finitely many lifts and their inverses. A word of length $n$ in these lifts has $N_B\le C^n$ for a fixed $C$. This proves \eqref{eq:dg1} of Theorem~\ref{thm:local}. Its escape estimate on Grassmannians works for every simple $A$, including when proper connected subgroups themselves have noncompact semisimple factors. Theorem~\ref{thm:local} gives the claim.

For context, the separation argument in MY (see also \cite[Appendix]{DH}) uses pairs of distinct words in a free subgroup near the identity in $B$. Pigeonholing gives elements arbitrarily close to the identity there at polynomial cost in $A$-height. A bounded number of conjugates have trivial common centralizer in $A$. An element violating the height estimate would commute with all these conjugates by discreteness.

\subsection{Stabilizers}\label{sub:proj2}

Pass first to the center-free case. We give the reduction to MY~\cite[Theorem~3]{MY} to specify the quantifiers. Work in a Borel model of the action with closed stabilizers. The distribution of the stabilizer Lie algebra is adjoint-invariant. In each simple factor choose a nontrivial element in a real split torus with positive adjoint eigenvalues. On any Grassmannian a recurrent point for this element is fixed, by the largest nonzero weight component of its exterior line. Apply probability recurrence to countably many conjugates dense in each conjugacy class. Almost surely the Lie algebra is invariant under all these conjugates and thus under $G$, by simplicity. It is an ideal. There are finitely many ideals, so it is constant almost surely by ergodicity. A nonzero ideal makes some factor act trivially almost everywhere and the probability space is a point by irreducibility.

We may now assume that stabilizers are discrete and nontrivial almost surely. For the splitting $G=A\times B$, the map $x\mapsto\overline{p_A(G_x)}$ is $B$-invariant and therefore essentially constant. Its value is normal in $A$. If it were trivial the stabilizer map itself would be $A$-invariant, hence essentially constant with discrete normal value, impossible. The same reasoning for each proper subproduct shows dense projection there. Indeed a proper normal subgroup of a center-free semisimple product has trivial projection on some factor. This is MY~\cite[Lemma 4]{MY}.

By \S\ref{sub:proj1} almost every stabilizer projects to a group with local spectral gap in $A$. For compatibility with the convention of MY, inversion on the unimodular group $A$ changes left translations to right translations. The inequality applies to a locally square-integrable function by subtracting its average and cutting it off outside the union of the test set and the finitely many translates involved. Both $A$ and $B$ act ergodically. MY Theorem 3 applies with constants allowed to depend on the stabilizer and gives lattice stabilizers almost surely.

Lattice stabilizers imply essential transitivity, as in \cite[Lemma~5.5]{HT}. For almost every $x$ push the invariant probability of $G/G_x$ to the orbit of $x$. This is a measurable invariant assignment of probability measures. For measurability one may integrate on a measurable fundamental domain for the right action of $G_x$ on $G$ and normalize. Choose representatives by minimizing a proper continuous function in each coset, breaking finite ties by a fixed Borel order. Membership in the resulting domain is measurable by enumerating the discrete stabilizer. The assignment is almost surely constant by ergodicity. Distinct orbits give mutually singular probabilities since each orbit is the Borel image of an injective Borel map from $G/G_x$. Thus one orbit has full measure.

Finally for finite center take the quotient of both the group and the space by $Z(G)$. The action remains irreducible and $G_{Z(G)x}$ in the original group is $Z(G)G_x$. Trivial stabilizers in the quotient give central stabilizers upstairs. The inverse image of a single quotient orbit is already a single $G$-orbit. This proves Theorem~\ref{thm:stuck}. $\square$

\subsection{A scalar gap on a lattice quotient}\label{sub:two}

\begin{corollary}\label{cor:scalar}
Let $A,B$ be connected center-free noncompact simple real Lie
groups. Let $\Gamma<A\times B$ be a lattice with both projections
dense. Each simple factor has a spectral gap on the mean-zero part
of $L^2((A\times B)/\Gamma)$.
\end{corollary}

This is a special case of \cite[Theorem~5.10]{BGL}. We give a proof
from local spectral gap which avoids arithmeticity.

\begin{proof}
Put $G=A\times B$. By \S\ref{sub:proj1} the projection into either factor has local spectral gap. Apply Machado--Yifrach, Corollary 1 and equation (12)~\cite{MY} to the transitive probability space $G/\Gamma$. Each factor acts ergodically by density of the other projection, and the stabilizers are conjugates of $\Gamma$. In the order $A,B$, their orbit estimate bounds the norm of each continuous mean-zero $u$ from above by a constant times
\[
\left\|\sup_{b\in Q}|u(b^{-1}\cdot)-u(\cdot)|\right\|_2
\]
for a compact $Q\subset B$. Almost $B$-invariant mean-zero unit vectors could be approximated by continuous compactly supported mean-zero ones. Convolve these on $B$ by one fixed continuous compactly supported probability density $\psi$. The norms still tend to one. The displayed expression for the smoothed vectors is bounded by
\[
2\|\psi\|_\infty\int_{Q\,\operatorname{supp}\psi\ \cup\ \operatorname{supp}\psi}
\|u(h^{-1}\cdot)-u\|_2\,dh
\]
for the original approximants, by subtracting the constant-in-$h$ value and using Minkowski. It tends to zero. This proves the scalar $B$-gap. Reverse the factors for the $A$-gap.
\end{proof}

For the extension criterion of \cite[Theorem~3.1]{Lattice}, one
needs a scalar gap on $B$ and a tensor gap on $A$. The latter
follows from the scalar gap on $A$ by \cite[Remark~3.4]{Lattice}
since $B$ acts mixingly on the mean-zero space by ergodicity and
Howe--Moore. Thus the local estimate supplies both inputs.
\clearpage
\markboth{References}{References}
\phantomsection\addcontentsline{toc}{section}{References}
\raggedright

\end{document}